\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Worst-case effective sample size and the Lovász theta function under adaptive replication}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\title[Effective sample size and Lov\'asz theta]{Worst-case effective sample size and the Lov\'asz theta function under adaptive replication}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfkeywords={Effective sample size, covariance uncertainty, adaptive design, Lovasz theta function, semidefinite programming}}
\begin{document}
\begin{abstract}
For a common mean observed through correlated source errors
and independent replication noise, we identify the worst-case
effective sample size with the Lov\'asz number of the covariance
graph in the limit of many readings. A weighted theta formula
gives the continuous budget risk. With integer budgets we determine
the minimax risk over all randomized sequential designs and all
estimators by a semidefinite program. A finite mixture of fixed designs is
optimal and improves strictly on fixed allocation for a five-cycle.
\end{abstract}
\maketitle

\section{The estimation problem}

Independent replication divides squared error by the number of
copies, as in
\cite[\S1.2]{guide}. Repeated measurements often share a source
error which survives this averaging. For example, observations from
the same sensor share a calibration offset. We ask how to distribute
a budget when the offsets may themselves be correlated. Wiens
\cite{wiens} studies covariance classes for which a scalar multiple
of the identity is least favourable. Here the least favourable covariance can depend
on the allocation.

There are $n$ sources. Choose deterministic efforts $m_i\ge0$ at
costs $c_i>0$, with $\sum c_i m_i\le B$ and $B>0$. Observe
\[
 Y_i=\mu+Z_i+\eta_i\qquad(m_i>0).
\]
Here $\mu\in\mathbb R$ is unknown. All errors are centered. The
$\eta_i$ are independent of each other and of $Z$ and have variance
$v_i/m_i$, $v_i>0$. For integer efforts they may be averages of
independent readings. Let the covariance $C$ of $Z$ belong to
\[
 \mathcal C=\{C\succeq0:C_{ii}\le s_i^2,\
             |C_{ij}|\le b_{ij}\ (i<j)\},
\]
with $s_i>0$ and $b_{ij}\ge0$. For a graph $G$ of possible dependence,
set $b_{ij}=0$ on nonedges and $b_{ij}=s_i s_j$ on edges.

Let $R(B)$ be the infimum over efforts and all estimators of the
worst mean squared error over $\mu$ and all allowed laws. Put
$\tau_i=\sqrt{c_iv_i/B}$ and write $\Delta$ for the probability
simplex.

\begin{theorem}\label{main}
The risk is
\begin{equation}\label{primal}
 R(B)=\min_{w\in\Delta}
 \left\{\max_{C\in\mathcal C}w^\top Cw+(\tau^\top w)^2\right\}.
\end{equation}
An optimal estimate is $\sum w_iY_i$, omitting zero weights, with
\begin{equation}\label{alloc}
 m_i=\frac{B w_i\sqrt{v_i/c_i}}{\sum_j w_j\sqrt{v_j c_j}}.
\end{equation}
The square root of the risk is the largest $\rho$ for which
$C\in\mathcal C$, $t\in\mathbb R^n$ and $a\ge0$ satisfy
\begin{equation}\label{sdp}
 \begin{pmatrix}
  1&t^\top&a\\ t&C&0\\ a&0&1
 \end{pmatrix}\succeq0,\qquad
 t_i+a\tau_i\ge\rho\quad(1\le i\le n).
\end{equation}
Optimal dual multipliers for the last $n$ inequalities give optimal
weights $w$.
\end{theorem}

\begin{proof}
Fix the efforts and restrict to observed coordinates. Write
$D=\operatorname{diag}(v_i/m_i)$ there. For fixed $C$ the Gaussian
submodel and a $N(0,L)$ prior for the mean give Bayes risk
\[
 (L^{-1}+\mathbf1^\top(C+D)^{-1}\mathbf1)^{-1}.
\]
Letting $L$ tend to infinity bounds the worst risk below by
$\min_{\mathbf1^\top w=1}w^\top(C+D)w$, by completing the square.
Maximizing over $C$ and applying the convex minimax theorem
\cite{sion} interchanges maximum and minimum, since the covariance
set is compact convex. The resulting risk is attained by a linear
estimator for all allowed laws. Sign changes of coordinates preserve
the covariance set. Replacing $w$ by $|w|/\|w\|_1$ can therefore only
decrease worst risk. For nonnegative weights Cauchy--Schwarz gives
\[
 B\sum_i \frac{w_i^2v_i}{m_i}
 \ \ge\ \left(\sum_i w_i\sqrt{v_ic_i}\right)^2,
\]
with equality in \eqref{alloc}. This proves \eqref{primal}.

Represent $C$ by vectors $z_i$ with Gram matrix $C$. The block
constraint in \eqref{sdp} is equivalent to $t_i=\langle x,z_i\rangle$
for some $x$ with $\|x\|^2+a^2\le1$, by a Gram representation with
one additional orthogonal unit vector. Hence for each $w\in\Delta$,
\[
 \max_{C,t,a}\sum_i w_i(t_i+a\tau_i)
 =\sqrt{\max_C w^\top Cw+(\tau^\top w)^2},
\]
where on the left only the block constraint, $a\ge0$ and
$C\in\mathcal C$ are imposed. Indeed the inner maximization pairs
$(x,a)$ with $(\sum w_i z_i,\tau^\top w)$, whose last coordinate is
positive. Minimize over the simplex and interchange by compact convex
minimax. The minimum of a linear form on the simplex is its least
coordinate, giving \eqref{sdp}. Dualizing just the inequalities
$t_i+a\tau_i\ge\rho$ forces nonnegative multipliers summing to one
and gives the displayed minimization in $w$.
\end{proof}

\section{A graph formula}

For nonnegative $q_i$, use the weighted Lov\'asz number in its
orthogonal representation form \cite{knuth,lovasz},
\[
 \vartheta(G,q)=\min_{h,u_i}\max_i
 \frac{q_i}{|\langle h,u_i\rangle|^2}.
\]
The vectors are unit vectors, $u_i\perp u_j$ on nonedges, and
zero numerators are omitted, with $\vartheta(G,0)=0$. Write $\vartheta(G)=\vartheta(G,\mathbf1)$.

\begin{corollary}\label{corollary1}
Under the graph constraints, $\sqrt{R(B)}$ is the largest $\rho$
for which some $a\in[0,1]$ satisfies
\[
 \vartheta\left(G,\left(
 \frac{(\rho-a\tau_i)_+^2}{s_i^2}\right)_{i=1}^n\right)\le1-a^2.
\]
If all $s_i=s$ and $c_i v_i=\kappa$, then
\[
 R(B)=\frac{s^2}{\vartheta(G)}+\frac{\kappa}{B}.
\]
\end{corollary}
\begin{proof}
Increase the lengths of the $z_i$ to $s_i$ using separate orthogonal
directions if necessary. For $a<1$ take $x=\sqrt{1-a^2}\,h$, padding
by a perpendicular component, and $z_i=s_i u_i$. Change signs to
make their pairings nonnegative. The inequalities in \eqref{sdp}
are equivalent to the theta condition. At $a=1$ they reduce to
$\rho\le\min_i\tau_i$. In the common-scale case maximize
$a\sqrt{\kappa/B}+s\sqrt{1-a^2}/\sqrt{\vartheta(G)}$.
\end{proof}

For a reference source of variance $s^2$ measured without replication
noise, $N$ independent sources have averaging risk $s^2/N$. We
therefore measure effective sample size by $s^2$ divided by minimax
risk. In the common-scale model this gives
\[
 N_{\rm eff}(B)=\left(\vartheta(G)^{-1}+
                 \kappa/(Bs^2)\right)^{-1}.
\]
The same limiting value $\vartheta(G)$ will hold under sequential
integer sampling.

\begin{example}
For the five-cycle and $s_i=1$, symmetry makes uniform weights
optimal at common $\tau_i$. Averaging the maximizing covariance over
the cycle and increasing diagonal entries to one gives
$I+rA_{C_5}$, where $A_{C_5}$ is the adjacency matrix. Its smallest
adjacency eigenvalue is $-(1+\sqrt5)/2$, by the discrete Fourier
basis. Thus $r=(\sqrt5-1)/2$ is optimal. The persistent part of the
risk is $(1+2r)/5=1/\sqrt5$, below the $1/2$ from selecting a largest
independent set.
\end{example}

\section{Integer efforts}

Let $C_*=\sum_i c_i$. For $B>C_*$ solve the continuous problem at
$B-C_*$ and round positive efforts up, retaining its weights.
The resulting cost is at most $B$. Its risk satisfies
\[
 R(B)\le R_{\rm integer}(B)
 \le R_{\rm rounded}(B)\le R(B-C_*)\le
 \frac B{B-C_*}R(B).
\]
Indeed rounding up decreases each independent variance. The final
comparison follows by inserting the weights optimal at $B$ into
\eqref{primal} at $B-C_*$. More precisely only the replication term
of those weights incurs the displayed factor.

\begin{proposition}\label{proposition2}
Suppose the graph is empty, all costs equal $c$, and $M=\lfloor B/c\rfloor
\ge1$. For integer efforts the optimal allocation is obtained by
repeatedly giving one reading to the source with largest current
value of
\[
 \frac{v_i}{(v_i+s_i^2m_i)(v_i+s_i^2(m_i+1))}.
\]
The minimax risk is the reciprocal of
$\sum_i m_i/(v_i+s_i^2m_i)$ at that allocation.
\end{proposition}
\begin{proof}
For a fixed allocation the diagonal covariance with entries $s_i^2$
is worst for all weights simultaneously. Inverse variance weighting
attains the stated risk, with the Gaussian lower bound as before.
Each source contributes a decreasing sequence of increments to the
reciprocal risk, beginning at $m_i=0$. The displayed increment is
obtained by subtraction. Taking the $M$ largest increments is feasible
since each selected increment can be preceded by all earlier ones
from that source, breaking ties in order.
\end{proof}

For example, if $v_i=s_i=1$, each source receives either
$\lfloor M/n\rfloor$ or $\lceil M/n\rceil$ readings. For $M<n$
this gives risk $2/M$, while the continuous risk is $1/n+1/M$.
The integer penalty can therefore approach a factor of two when
many more sources than readings are available.

\section{Sequential sampling with an integer budget}

Each visit to source $i$ now returns $\mu+Z_i+\xi_{ij}$, where $j$
counts visits to $i$. All the $\xi_{ij}$ are centered and independent
of one another and of $Z$, with variance $v_i$. A policy may use
private randomness independent of the errors, and choose its next
source or stop based on its observations. It spends at most $B$ on
every run. Assume $B\ge\min_i c_i$ and write $\mathcal M$ for the
finite set of nonzero affordable integer allocations. Policies may
be taken to make at least one visit, since an unused first reading
can be ignored. For each $m\in\mathcal M$ let $J=\{i:m_i>0\}$ and put
\[
 \Sigma_m(C)=C_{JJ}+\operatorname{diag}_{i\in J}(v_i/m_i),
 \qquad
 d_m(C)=\frac{1}{\mathbf1^\top\Sigma_m(C)^{-1}\mathbf1}.
\]
The worst risk averages over both observations and private randomness,
with the law of the errors fixed before the random choices.

\begin{theorem}\label{sequential}
The minimax risk over all such policies and estimators is
\begin{align*}
 R_{\rm seq}(B)
 &=\max_{C\in\mathcal C}\min_{m\in\mathcal M} d_m(C)\\
 &=\max\{z:C\in\mathcal C,\quad
 \Sigma_m(C)\succeq z\mathbf1\mathbf1^\top\quad(m\in\mathcal M)\}.
\end{align*}
An optimal policy chooses at the outset from at most
$n(n+1)/2$ fixed allocations with linear estimators.
The result holds for any nonempty compact convex set of positive
semidefinite covariances.
\end{theorem}
\begin{proof}
Fix $C$ and take Gaussian errors and an independent $N(0,L)$ prior
on $\mu$. Condition also on the private seed. Given a stopped
transcript, its likelihood as a function of $\mu$ is the fixed
design likelihood for the realized observations up to a factor
independent of $\mu$. Indeed, condition first on $Z$. The density
is the product of the selected independent noise densities times
the indicator that the recorded choices and stop agree with the
rule. This indicator is determined by the transcript. Integrating
out $Z$ proves the assertion even for singular $C$.

In the fixed design likelihood the within-source deviations are
independent of the sample means and have a law free of $\mu$.
The posterior variance for a transcript with counts $m$ is thus
$(L^{-1}+1/d_m(C))^{-1}$. It is at least the minimum over
$\mathcal M$. Let $L\to\infty$ and maximize over $C$ to obtain the
lower bound.

For the upper bound use signed weights $w$ supported on $J$ with
$\mathbf1^\top w=1$. The linear risk for a fixed design is
\[
 \operatorname{tr}(Cww^\top)+b,\qquad
 b=\sum_{i\in J} w_i^2 v_i/m_i.
\]
At fixed $C,m$ the minimizing weights on $J$ are
$d_m(C)\Sigma_m(C)^{-1}\mathbf1$ and give risk $d_m(C)$. They are
uniformly bounded by compactness and finiteness of $\mathcal M$.
Restrict all weights to a closed ball containing these minimizers.
The convex hull of the resulting pairs $(ww^\top,b)$ is compact.
Minimizing the worst linear risk on this hull and applying
\cite{sion} gives the lower bound as an attainable value, since the
minimum for fixed $C$ occurs already among the original pairs.
Let $C_*$ maximize the lower bound. Every pair $(H,b)=(ww^\top,b)$
in an optimal mixture has $\operatorname{tr}(C_*H)+b=R_{\rm seq}(B)$,
since each term is at least that large and the average is at most
that large. All pairs also satisfy $\mathbf1^\top H\mathbf1=1$.
These two independent affine constraints leave dimension at most
$n(n+1)/2-1$. Carath\'eodory's theorem on that affine space proves
the support bound.
Finally $\Sigma_m(C)-z\mathbf1\mathbf1^\top\succeq0$ is equivalent
to $z\le d_m(C)$ by conjugating with $\Sigma_m(C)^{-1/2}$.
\end{proof}

\begin{corollary}\label{efficiency}
For the original covariance caps,
\[
 R(B)\le R_{\rm seq}(B)\le R_{\rm integer}(B).
\]
In particular the limiting effective sample size in the common-scale
graph model is $\vartheta(G)$, even for adaptive replication.
If $c_i=1$, $s_i=s$, $v_i=v$ and $B=M$ is an integer, then
\[
 R_{\rm seq}(M)=s^2/\vartheta(G)+v/M+O(M^{-3})
\]
as $M\to\infty$ for a fixed graph.
\end{corollary}
\begin{proof}
Relaxing integer counts in Theorem \ref{sequential} and applying
Cauchy--Schwarz gives the lower bound
$\max_C\min_{\mathbf1^\top w=1}\{w^\top Cw+(\tau^\top |w|)^2\}$.
Interchange by \cite{sion} and apply sign symmetry as in Theorem
\ref{main} to get $R(B)$. Fixed allocations give the upper bound,
and rounding gives the limit.

For the rate fix any optimal persistent weights $w$ in
\eqref{primal}. Round $Mw_i$ on their positive support to floors
or ceilings summing to $M$, which gives positive counts for large
$M$. The excess over the continuous risk is
\[
 v\sum_{w_i>0}\frac{w_i^2}{m_i}-\frac vM
 =\frac{v}{M^2}\sum_{w_i>0}\frac{(Mw_i-m_i)^2}{m_i}
 =O(M^{-3}).\qedhere
\]
\end{proof}

\begin{example}\label{pentagon}
On $C_5$ take $c_i=v_i=s_i=1$, $B=3$, and $r=(\sqrt5-1)/2$.
Then
\[
 R_{\rm seq}(3)=\frac{2(2+r)}{6+r}<\frac67=R_{\rm integer}(3).
\]
For a fixed design with three distinct sources there is an edge.
Taking unit diagonal and correlation one just on this edge gives
pair-average variance $3/2$ and isolated variance $2$, hence a
lower bound $6/7$. With at most two sources, independent offsets
give at least $6/7$, attained by counts $2,1$ on a nonedge.

At $C=I+rA_{C_5}$, a one-edge triple gives variances $(2+r)/2$
and $2$, hence the claimed sequential risk.
For a three-vertex path the optimal weights are proportional to
$(2-r,2-2r,2-r)$, hence positive. Removing one edge can only
decrease the risk at those weights. For counts $2,1$ the minimizing
weights are also positive since the covariance is smaller than both
variances, so deleting any edge gives a lower bound $6/7$.
One source does worse. Extra readings can be ignored.

Conversely, rotate a one-edge triple uniformly around the cycle and
use its optimal weights for $I+rA_{C_5}$. The resulting risk is
unchanged by cyclic averaging of the adversary's covariance.
Increasing its diagonal to one leaves a feasible matrix $I+tA_{C_5}$
with $t\le r$. The weights are positive, so the worst case occurs
at $t=r$.
\end{example}

\end{document}